\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\newcommand{\F}{\mathbb F}

\newcommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\opening}[2]{\hypersetup{pdftitle={#1},pdfsubject={#2}}
\begin{center}\vspace*{-1mm}{\LARGE\bfseries #1\par}\vspace{3mm}
{\large Eren Ercan}\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}\end{center}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\newcommand{\Mat}{\operatorname{Mat}}
\begin{document}
\newcommand{\aug}{\mathfrak a}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\EL}{\operatorname{E}}
\newcommand{\gr}{\operatorname{gr}}
\opening{Passman's conjecture for generalized Golod--Shafarevich groups}{Elementary quotients, Kazhdan groups and primitive ideals}
\begin{abstract}
Let $\Gamma$ be a finitely generated group with dense image in a generalized Golod--Shafarevich pro-$p$ group. We construct a Cantor set of kernels giving pairwise noncommensurable just infinite residually $p$ torsion quotients with property \textup{(T)}. Over every field of characteristic $p$ the group algebra of every finite-index subgroup of each quotient is primitive. This remains true for every finite diagonal image. Their kernels give incomparable primitive ideals of the original group algebra, with pairwise common primitive overideal equal to the augmentation ideal alone. In particular Passman's locality conjecture holds throughout this class. For each prescribed rank at least three we map one open subgroup onto elementary groups by imposing the entries of the original relators in a complete associative algebra. A separate criterion on associative relations yields free subalgebras in the kernel of the natural group algebra map for two-generator Golod examples.
\end{abstract}
\tableofcontents
\section{Modular group algebras}
Fix $k=\F_p$ and a field $K$ containing $k$. Passman \cite[Conjecture 12.1]{P} asks whether a finitely generated $p$-group with local group algebra over $K$ must be finite. Here a $p$-group has element orders powers of $p$, and locality means that the Jacobson radical is the augmentation ideal. A group is just infinite if it is infinite and every nontrivial normal subgroup has finite index. It is hereditarily just infinite if this holds for all finite-index subgroups. Commensurable groups have isomorphic finite-index subgroups.

\begin{theorem}\label{main}
Suppose $\Gamma$ is finitely generated and has dense image in a generalized Golod--Shafarevich pro-$p$ group. There is a family of $2^{\aleph_0}$ epimorphisms $\Gamma\to P_i$ with the following properties.
\begin{enumerate}
\item The $P_i$ are pairwise noncommensurable just infinite residually $p$ torsion $p$-groups with Kazhdan's property \textup{(T)}.
\item For every finite-index subgroup $V$ of any $P_i$, the algebra $K[V]$ has $|K|^{\aleph_0}$ pairwise nonisomorphic faithful simple modules.
\item In $K[\Gamma]$ the kernels of the induced maps are incomparable primitive ideals. For any two, the only primitive ideal containing both is $\aug_K(\Gamma)$, the augmentation ideal.
\end{enumerate}
The groups and maps can be fixed independently of $K$. Every finite-index subgroup of $\Gamma$ has the same number $|K|^{\aleph_0}$ of nonprincipal simple modules over $K$.
\end{theorem}

The hypothesis includes every abstract generalized Golod--Shafarevich group at $p$, by taking its pro-$p$ completion. Ershov and Jaikin-Zapirain proved existence of infinite Kazhdan quotients \cite{EJ} and of hereditarily just infinite quotients under positive weighted deficiency \cite[Corollary 1.6]{W}. The additional structure we need is an elementary group over the entire parameter algebra. It will give control of the Jacobson radical even for the prime field. The elementary quotient construction and its cardinality argument are independent of the group algebra results used in the last section.

\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.26\linewidth}YL{.16\linewidth}@{}}
\rowhead
Weighted presentation & Elementary quotients on algebras nil in every matrix size after extension of scalars & \link{entry}{Thm.}\\
One open subgroup & Continuum many hereditarily just infinite elementary images & \link{many}{Thm.}\\
Original group & Just infinite quotients with primitive modular group algebras & \link{main}{Thm.}\\
Finite diagonal images & Primitive ideals ordered by reverse inclusion of finite sets & \link{diag}{Thm.}\\
Arbitrary supergroup & Free associative subalgebras closed under matrix inversion & \link{free}{Cor.}\\
Associative relations & A free algebra in the kernel for two-generator Golod examples & \link{alg}{Thm.}\\
\bottomrule\end{tabularx}}

\section{The entry relations}
A weight on a finite alphabet $Y$ assigns numbers in $(0,1)$ to its letters. Multiply along words, giving $1$ to the empty word. For a series in $k\langle\!\langle Y\rangle\!\rangle$ take the greatest weight of a word occurring, with zero for the zero series. Write $W(S)$ for the sum of weights of members of a list $S$. We use the following form of the filtered Golod--Shafarevich inequality \cite[Sections 2 and 4]{S}. We give the dimension argument since our relations may be infinite series.
\begin{lemma}\label{ineq}
For a list $T$ of series of zero constant term with $1-W(Y)+W(T)<0$, the quotient by the closed ideal they generate is infinite-dimensional.
\end{lemma}
\begin{proof}
Put degree $-\log W$ on nonzero series, and use the quotient filtration on $B$. Suppose $B$ finite-dimensional. Then the closed defining ideal $I$ contains all words of some length, by compactness and discreteness of the finite quotient. Let $H$ be the sum of the dimensions of the graded pieces of $B$ weighted by the exponential of minus their degree. Thus $H\ge1$. A filtered surjection between finite filtered spaces has target weighted dimension at most the source's, by counting dimensions up to each degree. A subspace with its induced filtration and the corresponding quotient have weighted dimensions adding to the original one.

Map copies of $B$ shifted by the letter degrees onto the augmentation ideal of $B$ by $(b_y)\mapsto\sum b_y y$. This gives the quotient filtration by splitting a lift according to last letter. The kernel is generated on the left by the last-letter decompositions of members of $T$, reduced modulo $I$. Indeed lift the tuple and split its sum in $I$. In a product $a t b$ with $t\in T$, the part of $b$ with zero constant term gives zero after splitting and reduction. Limits cause no difficulty in the finite target. Each resulting generator has degree at least that of $t$ in the shifted space. A finite sublist suffices to generate the kernel. Consequently
\[
                 H W(Y) -(H-1)\ \le\ H W(T),
\]
which is impossible.
\end{proof}

For a pro-$p$ presentation $(X,R)$ measure a relator by the weight of $r-1$ under the Magnus substitution $x\mapsto1+u_x$ on the free pro-$p$ group. The generalized Golod--Shafarevich condition is the existence of such a presentation and weights with $1-W(X)+W(R)<0$, using the weights of the $u_x$ on $X$. We use the following precise consequence of Ershov and Jaikin-Zapirain \cite[Theorem 3.13, Lemma 3.18 and Proposition 3.19]{EJ}. For any $w,\delta,\epsilon>0$, there is a normal subgroup $H$ of $p$-power index in $\Gamma$ mapping onto the \emph{abstract} subgroup generated by the images of $X$ in a pro-$p$ presentation $(X,R)$ with $X$ finite and
\[
           W(X)=w,\qquad W(R)<\delta,\qquad
           \max_{x\in X} W(x)<\epsilon.
\]
Indeed take the inverse image of the open normal subgroup of Theorem 3.13. The auxiliary relations of Lemma 3.18 identify the two countable dense images in the quotient. This last step is needed for surjectivity on the discrete elementary group.

For a nonunital associative $k$-algebra $A$ set
\[
       \EL_m(A)=\langle x_{ij}(a)=1+e_{ij}a:\ a\in A,\ i\ne j\rangle
       \ \le\ \mathrm{GL}_m(k\oplus A).
\]
Here $e_{ij}$ is a matrix unit. Call an algebra affine if it is finitely generated as an algebra.

\begin{theorem}\label{entry}
Fix any $m\ge3$. One normal subgroup $H$ of $p$-power index in $\Gamma$ maps onto $\EL_m(A)$ for an infinite-dimensional affine $k$-algebra $A$ with $\bigcap_{j\ge1}A^j=0$. For every commutative $k$-algebra $C$ and every $s\ge1$, all elements of $\Mat_s(C\otimes_k A)$ are nilpotent. Moreover, for any sequence of positive words $v_i$ in the resulting generators of $A$ with $\sum_i W(v_i)<1$, the algebra $A/(v_i:i\ge1)$ remains infinite-dimensional. The weights are fixed before this sequence is chosen.
\end{theorem}
\begin{proof}
Take $l=m(m-1)$ and use the preceding presentation with
\[
                   w=4l,\qquad \delta=1/(4m^2),\qquad \epsilon=1/2.
\]
Order $X$ by decreasing weight, split it into consecutive blocks of $l$, and discard a possibly incomplete last block. Give each full block $b$ one variable $y_b$ of weight the least weight in that block. For $Y=\{y_b\}$ we have
\[
                  W(Y)\ \ge\ W(X)/l-\max_{x\in X}W(x)>7/2 .
\]
Indeed after the first block each block has weight at most $l$ times the preceding minimum, including the discarded tail.

\begin{center}
\begin{tikzpicture}[>=Latex,font=\small]
\node[align=center] (x) at (0,0) {one block of $X$\\$l$ generators};
\node[align=center] (y) at (5,0) {one variable $y_b$\\all $x_{ij}(y_b)$};
\node[align=center] (r) at (10.4,0) {each $r-1$\\at most $m^2$ entries};
\draw[->,thick,sea] (x)--node[above] {minimum} (y);
\draw[->,thick,sea] (y)--node[above] {substitute} (r);
\end{tikzpicture}
\end{center}
Send each block bijectively to the indicated elementary matrices, and discarded letters to identity. This is a continuous map from the free pro-$p$ group into matrices congruent to identity over the series algebra, an inverse limit of finite $p$-groups by truncation. In the Magnus expansion each $u_x$ is replaced by a single matrix entry of at most its own weight or by zero. Each entry of the image of $r-1$ thus has weight at most $W(r)$. Impose all those entries as relations, of total weight less than $1/4$.

For every size $s$ and finite list of nonempty words take the generic $s$ by $s$ matrix $M$ of linear combinations from the list with independent commuting indeterminates as coefficients. Enumerate these countably many matrices. For matrix number $i\ge1$, impose all the coefficients of every entry of $M^{N_i}$ as relations. With $d$ indeterminates there are at most $s^2\binom{N_i+d-1}{d-1}$ such coefficients, each of weight at most $2^{-N_i}$. Take $N_i$ large enough that the sum is below $2^{-i-2}$. Empty lists require no relations.

Form the complete quotient $B$ by the closed ideal of both lists, and take for $A$ the nonunital algebra generated by the variables inside $B$. By Lemma~\ref{ineq} the quotient remains infinite-dimensional even after adding the indicated words of total weight less than one. The polynomial image is dense in each complete quotient. A finite-dimensional subspace over $k$ is finite and closed. This proves the assertions on dimension, including the one for the ordinary algebraic quotient. The powers of $A$ lie in the images of the corresponding length filtrations of the series ring, whose intersection is zero by closedness. Specialization of the commuting indeterminates proves the scalar extension assertion, including for commutative rings with zero divisors.

The substitution now kills $R$ and hence its closed normal closure. Its image on the abstract subgroup generated by $X$ contains all roots on every variable. Additivity and
\[
               [x_{ij}(a),x_{jh}(b)]=x_{ih}(ab)\qquad(i,j,h\text{ distinct})
\]
give every root on $A$. All generator images belong to $\EL_m(A)$, proving equality.
\end{proof}

\section{Continuum many elementary quotients}
\begin{theorem}\label{many}
For the fixed $H$ of Theorem~\ref{entry} there are $2^{\aleph_0}$ pairwise noncommensurable quotients $L=\EL_m(D)$ with $D$ a just infinite quotient algebra of $A$. Each $L$ is hereditarily just infinite, residually $p$, torsion and Kazhdan.
\end{theorem}
\begin{proof}
An infinite-dimensional affine algebra has a just infinite quotient. Indeed choose an ideal maximal among those of infinite codimension. If a chain had union of finite codimension, finitely many words spanning the quotient, together with their generator multiplications and the expressions for the generators, would witness finite codimension at a single stage. The same argument works in every infinite-dimensional quotient of $A$.

If the just infinite kernels in $A$ were a countable list $I_i$, for each choose a word of length at least $i+2$ outside $I_i$. Such a word exists since otherwise the quotient would be finite-dimensional. Their weights sum to less than one. Theorem~\ref{entry} and the preceding paragraph give a just infinite kernel containing all these words, a contradiction. In the Cantor space $2^A$ the set of these kernels is Borel. Ideal membership conditions are closed, finite codimension is expressed by a finite spanning list, and for every $a$ outside the ideal we require finite codimension on adjoining $a$. These involve only countably many tests on elements of $A$. By the perfect set theorem for uncountable Borel sets there are continuum many kernels. They yield distinct marked group quotients of $\EL_m(A)$ since one root detects the ideal. This group is finitely generated by the root commutator calculation. A countable group receives only countably many maps from it. A commensurability class of finitely generated groups is countable up to isomorphism, by passing to finite-index subgroups and their normal cores, then specifying a finite quotient, finitely many automorphisms and a finite multiplication table of coset representatives with coefficients in the core. This proves the count.

Fix such a quotient $D$. Each nonzero ideal contains a power of $D$, since every finite-dimensional nil algebra is nilpotent. All powers are nonzero, so $D$ is prime. Also $\bigcap_jD^j=0$: a nonzero intersection would give $D^j=D^{j+1}$ for some $j$, contrary to Nakayama's lemma on the finitely generated right module $D^j$ over $k\oplus D$. Here $D$ is the Jacobson radical and words of length $j$ generate this module. Consequently reduction modulo powers separates $L$ by finite $p$-groups. The matrix nil property makes $L$ torsion of $p$-power orders.

We detail the group arguments. For a nil algebra $I$, write $\Gamma_m(I)=1+\Mat_m(I)$. The quotient by $\EL_m(I)$ is nilpotent of class at most two \cite[Lemma 3]{Sub}. Indeed elimination leaves diagonal units, which normalize $\EL_m(I)$. The two successive pivots of $x_{ij}(a)x_{ji}(b)$ give equality of the single diagonal classes on $1+ab$ in position $i$ and $1+ba$ in position $j$. Every unit on $1+I^2$ factors as a product of such $1+ab$, by removing one summand at a time. Its class can therefore be moved off any given position, so it is central. Diagonal commutators are of this form.

By the universal lattice theorem \cite[Theorem 1.1]{T}, $\EL_m(k\oplus D)$ has property \textup{(T)}. Its finite-index kernel over $k$ contains $L$ with nilpotent quotient by the preceding paragraph. This quotient is finite since a discrete amenable Kazhdan group is finite. Thus $L$ has property \textup{(T)}. For every $j$, $\EL_m(D^j)$ has finite index in $L$: the intersection with $\Gamma_m(D^j)$ has finite index and its quotient by $\EL_m(D^j)$ is finitely generated nilpotent torsion.

We use the three-coordinate extraction lemma \cite[Lemma 2]{Sub}: a subnormal subgroup of $\EL_m(D)$ with a nonscalar element contains $\EL_m(J)$ for some nonzero ideal $J$ of the prime radical algebra $D$. A scalar here means a scalar matrix with central coefficient. There is no nonzero central nilpotent in a prime algebra. Hence every nonidentity subnormal subgroup has finite index. In particular $L$ is just infinite. It has no nontrivial finite conjugacy class: the normal closure of such a class would be finitely generated torsion with centre of finite index and therefore finite. For $U$ of finite index and $N\lhd U$, intersect $N$ with the normal core of $U$. The intersection is subnormal in $L$. If trivial then $N$ is finite, so each member has finite conjugacy class in $L$, forcing $N=1$. Otherwise $N$ has finite index. This proves hereditary just infiniteness.
\end{proof}

\section{Returning to the original group}
\begin{proof}[Proof of Theorem~\ref{main}]
For each $H\twoheadrightarrow L$ in Theorem~\ref{many} let $N_1,\ldots,N_t$ be the distinct conjugates of its kernel in $\Gamma$. Write
\[
          B=\Gamma/\bigcap_i N_i,\qquad
          U=H/\bigcap_i N_i\ \le\ \prod_{i=1}^t H/N_i .
\]
All factors are copies of $L$. The group $B$ is torsion $p$ since $U$ and $B/U$ are. It is residually $p$: a nonidentity element of $U$ survives a finite $p$-quotient of $U$, and intersecting the conjugates of that kernel gives a finite $p$-quotient of $B$ still detecting it.

In the $i$th factor every $N_j$ for $j\ne i$ has nontrivial image by just infiniteness and distinctness of kernels. Each image therefore has finite index. Two finite-index normal subgroups have nontrivial commutator since otherwise their intersection would be abelian of finite index, impossible in an infinite finitely generated torsion group. Iterating, $\bigcap_{j\ne i}N_j$ has finite-index image in the $i$th factor, with the empty intersection taken as $H$. Thus $U$ contains the product of its subgroups $U_i$ supported on single factors, and this product has finite index. Conjugation by $B$ permutes these subgroups transitively.

The centre of $U$ is trivial by projection, so $C_B(U)$ is finite and intersects $U$ trivially. Set $P=B/C_B(U)$. This quotient is still residually $p$ since finite subsets are closed in the pro-$p$ topology. It contains $U$ with trivial centralizer, since commutators with $U$ belong to $U$. It has property \textup{(T)} by finite products and finite index. A nontrivial normal subgroup of $P$ meets $U$ nontrivially by taking commutators. A nonidentity coordinate of such an element fails to centralize $U_i$ since $L$ has infinite nonidentity conjugacy classes. The resulting commutator is supported in that coordinate. Hereditary just infiniteness there and transitivity give finite index in $P$. Thus $P$ is just infinite.

These $P$ represent continuum many commensurability classes. To see this, two commensurable finite powers of hereditarily just infinite groups as above have commensurable factors. In a common finite-index subgroup take a subgroup supported on one coordinate of the first product, of finite index there. Under the other embedding some projection has infinite image, hence is injective by just infiniteness. The image is normal in a finite-index subgroup of the corresponding factor, so has finite index. This proves the assertion.

The Levitzki radical of $D$ is zero: a nonzero ideal contains a power $D^j$, finitely generated by words of lengths $j$ through $2j-1$ and not nilpotent. Theorem 2 of \cite{Adj} gives $|K|^{\aleph_0}$ faithful simple modules for the group algebra of every finite-index subgroup of the product of copies of $L$. The finite-index lemma \cite[Lemma 6]{Adj} passes this count from a normal subgroup of finite index to the whole group when every nonidentity conjugacy class is infinite. It applies to $P$ by just infiniteness and torsion as above, and to each finite-index subgroup $V$ by using $V\cap U$. Inflating the modules proves the assertion for subgroups of $\Gamma$. For the upper bound a cyclic module is determined by a left ideal with at most countably many basis elements.

Finally the group kernels in $\Gamma$ are distinct. Their pairwise products have finite $p$-power index by just infiniteness. The corresponding group algebra kernels are primitive by faithfulness on the quotients, and are incomparable since a group element is detected by its difference from one. Factoring by the sum of two such ideals gives the group algebra of the finite $p$-group quotient by the product of the two kernels. This has augmentation as its only primitive ideal.
\end{proof}

\begin{theorem}\label{diag}
The kernels in Theorem~\ref{main} can be chosen to form a Cantor
set $C\subset 2^\Gamma$ in the topology of pointwise membership.
For every nonempty finite $F\subset C$ put
\[
 P_F=\Gamma/\bigcap_{N\in F}N,\qquad
 J_F=\ker\big(K[\Gamma]\longrightarrow K[P_F]\big).
\]
Then $P_F$ has finite index in $\prod_{N\in F}\Gamma/N$.
It is a residually $p$ torsion $p$-group with property \textup{(T)}.
Every finite-index subgroup has $|K|^{\aleph_0}$ pairwise
nonisomorphic faithful simple modules over its group algebra.
In particular the $J_F$ are primitive and
\[
                   J_F\subseteq J_E\quad\Longleftrightarrow\quad E\subseteq F .
\]
\end{theorem}
\begin{proof}
Take a Cantor subset of the just infinite algebra kernels in the
proof of Theorem~\ref{many}. The corresponding kernels in $H$
also form a Cantor set $X$. The map is injective by the root
test and continuous since membership of a word tests finitely
many matrix entries modulo the ideal.

On $X^2$ commensurability of the two quotients is a countable
union of closed relations. Indeed take two finite tuples of the
same length in $H$, each generating a finite-index subgroup.
Require that every word on the tuples belong to the first
kernel on the first tuple exactly when it belongs to the second
kernel on the second tuple. This is closed and specifies an
isomorphism of the image subgroups. Conversely, given an
isomorphism, take generators of both inverse images in $H$
and pair each generator with a lift of its correspondent,
using the inverse isomorphism for the second list. Concatenate
the lists. Each closed relation has countable sections by the
countability argument in Theorem~\ref{many}, hence empty interior.

Starting from $X$, split each current clopen set into two disjoint
nonempty clopen subsets of diameter at most $2^{-n}$ at step $n$,
using any compatible metric. Shrink them so that every ordered
pair of distinct subsets has product disjoint from the first $n$
closed relations. This is possible one pair at a time since
the complements are dense open. The limiting Cantor set therefore
gives pairwise noncommensurable $L$.

The passage to $P$ is continuous on kernels. For a fixed
$g\in\Gamma$ test $[g,h]$ against all conjugates of the kernel in
$H$, for $h$ in a finite generating set of $H$. A fixed list of
coset representatives suffices to enumerate the conjugates.
These tests say exactly that $g$ centralizes the image of $H$
in $B$. The map is injective by the finite-power argument in
Theorem~\ref{main}. Its compact image gives $C$.

Apply the iterated commutator argument of that theorem to the
distinct kernels in $F$. It gives a subgroup of finite index on
each single coordinate, hence the finite-index assertion and
the group properties. The intersection of $P_F$ with the product
of the subgroups $U$ is normal of finite index and itself has
finite index in a finite product of elementary groups. Each
nonidentity element of $P_F$ has infinite conjugacy class by
projection, also under any finite-index subgroup. Intersecting
again with that subgroup, Theorem 2 and Lemma 6 of \cite{Adj}
give the module assertion. Finally if $N\in E\setminus F$, apply
the same commutator argument to $F\cup\{N\}$ to find $g$ in all
kernels of $F$ outside $N$. Then $g-1\in J_F\setminus J_E$.
The reverse implication follows by factorization.
\end{proof}

\begin{corollary}\label{free}
If a group $G$ has a section satisfying the hypothesis of Theorem~\ref{main}, then $\Jac(K[G])\ne\aug_K(G)$. For every finite $d$ its augmentation ideal contains $d$ free associative generators defined over $k$ such that any square matrix over their unital algebra having a one-sided inverse over $K[G]$ has a two-sided inverse over their unital algebra.
\end{corollary}
\begin{proof}
A subgroup maps onto an elementary group as in Theorem~\ref{entry}. Apply Proposition 5 of \cite{MO} to this elementary group, and lift the free generators to the group algebra of the subgroup. Projection onto the subgroup coefficients is a bimodule retraction. Project the proposed inverse and then pass to the quotient. Freeness identifies the unital algebra upstairs and downstairs, giving the assertion. For one generator $z$, $1-z$ is therefore not left invertible, proving nonlocality.
\end{proof}

In particular the conclusion holds for positive power $p$-deficiency by the virtual Golod--Shafarevich theorem of Button and Thillaisundaram \cite[Theorem 9.4]{S}. The argument requires the large weighted presentation only for a section. An arbitrary subgroup of an adjoint group of a nil algebra need not come with such a presentation.

\section{Groups generated by units of a Golod algebra}
In the original algebra construction, the relations are imposed in an associative algebra. It is useful to have a test on these relations alone, as the abstract subgroup generated by the units has its own relations. Passman discusses the natural homomorphism to the algebra and Siderov's work on its kernel in \cite[Section 12]{P}.

Let $d\ge2$, and choose any finite $p$-group $Q$ generated by an ordered list of $d$ elements. Set $q=|Q|$ and let $\nu$ be the least positive integer with $\aug_k(Q)^\nu=0$. For $m\ge3$ put
\[
       t=\left\lfloor\frac{1+q(d-1)}{m(m-1)}\right\rfloor.
\]
For a nonzero series $r$ on $d$ variables let $o(r)$ be the shortest length occurring.
\begin{theorem}\label{alg}
Let $B=k\langle\!\langle u_1,\ldots,u_d\rangle\!\rangle/\overline{(T)}$ for a list $T$ of series of order at least $\nu$. Suppose for some $0<\theta<1$ that
\begin{equation}\label{cost}
             1+(mq)^2\sum_{r\in T}\theta^{\lfloor o(r)/\nu\rfloor}
                  < t\theta .
\end{equation}
Then the group $\Gamma_B=\langle 1+u_1,\ldots,1+u_d\rangle$ in $B^\times$ satisfies all conclusions of Theorem~\ref{main}. A normal subgroup of index $q$ has the elementary quotients of Theorem~\ref{many}. The same holds in the algebraic presentation with polynomial relations if the indicated generators are units there.

If the nonunital polynomial image $B_+$ generated by the $u_i$ is nil, then for every $d'\ge1$ the kernel of
\[
                  k[\Gamma_B]\longrightarrow k\oplus B_+
\]
contains $d'$ free associative generators. Their unital algebra has the matrix inverse property of Corollary~\ref{free}, also after extension of scalars to $K$. These assertions apply as well to the algebraic version with its own nil polynomial image.
\end{theorem}
\begin{proof}
Let $\mathcal F$ be free on $d$ letters and $H_0$ the kernel of its map to $Q$. Take a free Schreier basis of size $1+q(d-1)$, obtained by contracting a spanning tree in the labelled Cayley graph. Assign $m(m-1)$ of these generators to all roots on $y_1$, the next block to those on $y_2$, and so on through $y_t$, sending unused generators to identity. Use the series ring on the $y_j$, all of weight $\theta$. This gives a representation $\rho$ of $H_0$. Induce it to $\mathcal F$ on $q$ copies of the column module. With representatives $s_\alpha$ and $s_1=1$, the block in column $\alpha$ at row $g\alpha$ is
\[
                        \rho(s_{g\alpha}^{-1}g s_\alpha).
\]
All other blocks in that column are zero. In particular restriction to $H_0$ on the identity block recovers $\rho$.

Substitute the matrix for generator $i$ minus identity for $u_i$. The constant matrices of these differences are the regular permutation differences of $Q$ tensored with identity. Every product of $\nu$ of them has zero constant matrix. Thus a product of length $a$ has entries of order at least $\lfloor a/\nu\rfloor$ by splitting into blocks of length $\nu$. This makes substitution continuous on all series. The sum of weights for the entries of all substituted relations is bounded by the second term of \eqref{cost}. All entries have zero constant term by the order hypothesis.

Impose the entries. Use less than half the strict margin in \eqref{cost} on the generic matrix powers of Theorem~\ref{entry}, with $\theta^{N_i}$ replacing $2^{-N_i}$. The rest of the argument of that theorem applies, with any further positive budget below the remaining margin for killing words. In the countability argument of Theorem~\ref{many} choose the lengths so that their weights sum to less than this budget. Substitution factors through $B$, so all group relations hold. Reduction to constant matrices gives an epimorphism onto $Q$. Its kernel is the image of $H_0$, and projection on the identity block gives precisely the elementary group. The proof of Theorem~\ref{main} from Theorem~\ref{many} now applies. In the algebraic case the map to the complete quotient gives an epimorphism on the generated groups, so the same quotients are available.

Finally choose the free lifts in the proof of Corollary~\ref{free}. Their images are in $B_+$, so a common positive power of them lies in the kernel. These powers freely generate, and the projection of the free algebra onto the span of words in the powers is a bimodule retraction over that subalgebra. Indeed membership requires each run length of a single letter to be divisible by the chosen power. Adjoining whole powers at either end preserves membership and nonmembership. Projecting one-sided inverses proves the assertion over every $K$.
\end{proof}

For example take $d=2$, $m=3$, $Q$ cyclic of $p$-power order $q\ge24$, and $\theta=1/2$. Then $\nu=q$ and $t\ge4$. Any list with
\[
                      \sum_{r\in T}2^{-\lfloor o(r)/q\rfloor}<1/(9q^2)
\]
works. In particular, enumerate all nonzero polynomials without constant term in two variables over $k$. For nonzero polynomial number $j\ge1$ impose the homogeneous components of its $N_j$th power. For a polynomial of degree $a_j$ their contribution is at most $a_j N_j 2^{-\lfloor N_j/q\rfloor}$. Choose $N_j$ making this less than $2^{-j}/(9q^2)$. This gives two-generated torsion $p$-groups of the original Golod type, with the conclusion for every such choice of exponents. The kernel conclusion is stronger than failure of injectivity alone.

\begin{question}
Does every infinite finitely generated $p$-group have an infinite quotient whose group algebra is primitive over every field of characteristic $p$?
\end{question}
\newpage
\small
\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography keys \texttt{Sub}, \texttt{Adj}, \texttt{MO}.

\end{document}